\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Boundary sensitivity of Edwards--Anderson ground states near a parallel face},pdfauthor={Yan Ru Pei},pdfsubject={MSC 2020: 82B44, 60K35, 82D30},pdfkeywords={Edwards--Anderson model, spin glass, ground states, boundary conditions, boundary sensitivity, gauge transformation, strips}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{innerlthm}{Theorem}
\newenvironment{lthm}[1]{\renewcommand\theinnerlthm{#1}\renewcommand\theHinnerlthm{#1}\innerlthm}{\endinnerlthm}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\rp}{\rho_{\parallel}}
\newcommand{\Ev}{\mathcal E}
\newcommand{\Vo}{V^{\circ}}
\newcommand{\Eo}{E^{\circ}}
\newcommand{\din}{\partial_{\mathrm{in}}}
\newcommand{\symd}{\mathbin{\triangle}}
\newcommand{\Sb}{\mathbb S}

\newcommand{\Fs}{\mathsf F}
\newcommand{\hG}{\textup{(G)}}

\title{Boundary sensitivity of Edwards--Anderson ground states\\ near a parallel face}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24177269}{doi:10.5281/zenodo.24177269}}

\begin{document}
\maketitle

\begin{abstract}
Consider the Edwards--Anderson spin glass in a box $V\subset\Z^d$, $d\ge2$, with i.i.d.\ couplings whose law is symmetric and atomless, and let $\Ev_V$ be the event that the ground-state product $\sigma_i\sigma_j$ at an interior nearest-neighbour bond $\{i,j\}$ depends on the boundary condition.
For a bond at the centre of a cube of side $L$ and Gaussian couplings, Chatterjee proved $\Pp(\Ev_V)\ge1/(32L)$.
We prove $\Pp(\Ev_V)\ge1/(8d(\rp+1))$ for every interior bond of every box, where $\rp$ is the distance from the bond to the nearest face of $V$ parallel to it, and the same bound, with $\rp$ replaced by the distance to the hyperplane, for finite domains lying on one side of a lattice hyperplane parallel to the bond.
Hence $\Pp(\Ev_V)\ge1/(16dKr)$ for a bond at distance $r$ from the boundary whenever a parallel face lies within distance $Kr$ ($K\ge1$), and every interior bond of a cube of side $L$ has $\Pp(\Ev_V)\ge1/(4d(L+2))$, which exceeds $1/(32L)$ for $d=2$ and every $L$, and for $d\le7$ and $L$ large.
The proof abstracts Chatterjee's argument, which reverses the couplings on pieces of the boundary of a cube and follows the effect along paths; our witnesses are rotated and reflected copies of the box.
We show that this flip-and-path method cannot give more than $1/\rp$: every instance of it, on a box or a torus, uses at least $\rp$ witness edges.
The case of a bond whose nearest face is perpendicular to it, with all parallel faces far away, is left open.
On strips $\Z\times\Lambda$, whose long sides carry no boundary condition, the general-position bound fails: for laws with a bounded density bounded below near $0$, the sensitivity of an edge at distances $r\le R$ from the two ends is at most $Ce^{-cr}+C/R$.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Edwards--Anderson (EA) model \cite{EA} on a finite set $V\subset\Z^d$ assigns i.i.d.\ random couplings $J_{xy}$ to the nearest-neighbour edges and the energy $H(\sigma)=-\sum J_{xy}\sigma_x\sigma_y$ to $\sigma\in\{-1,1\}^V$.
Impose boundary values $\gamma$ on the vertex boundary $B$ of a box $V$ and let $\sigma^\gamma$ be the ground state, which is almost surely unique when the coupling law has no atoms \cite[p.~3]{Ch}.
A single spin $\sigma^\gamma_x$ always depends on $\gamma$, since reversing $\gamma$ reverses $\sigma^\gamma$; the natural local quantity is the product $\sigma^\gamma_i\sigma^\gamma_j$ at a nearest-neighbour bond $\{i,j\}$.
Let $\Ev_V$ be the event that $\sigma^\gamma_i\sigma^\gamma_j$ is not the same for all boundary conditions $\gamma$.
For background on short-range Ising spin glasses see \cite{Rev}.

Chatterjee proved that for $d\ge2$, $L\ge2$, Gaussian couplings, $V$ the box of side $L$ centred at the origin and $j$ a neighbour of the origin, $\Pp(\Ev_V)\ge1/(32L)$ \cite[Thm.~7, p.~9]{Ch}.
For the bond at the centre, the dependence on the boundary condition therefore decays at most like the inverse distance to the boundary, in contrast with the exponential decay proved for the magnetization of the two-dimensional random field Ising model \cite[Thm.~1.1]{DX}, \cite{AHP}, a contrast drawn in \cite[p.~9]{Ch}.
A bond at the centre of the box is at distance about $L/2$ from the boundary.
It is natural to ask whether the order $1/r$ persists for a bond at distance $r$ from the boundary in general position, for instance close to one face of a much larger box.
We are not aware of a proof of a lower bound of order $1/r$ for bonds away from the centre.
Our main result, Theorem~\ref{thm:A}, gives order $1/r$ whenever some face parallel to the bond lies within distance $O(r)$.
Theorem~\ref{thm:B} shows that the method behind it cannot give more than the inverse distance to the nearest parallel face, and Theorem~\ref{thm:C} shows that on strips, whose long sides carry no boundary condition, no lower bound of order $1/r$ holds in general position.
The remaining case, a bond whose nearest face is perpendicular to it while all parallel faces are far away, is stated as an open problem in Section~\ref{sec:open}.

\subsection{Main result}\label{sec:main}

Let $e_1,\dots,e_d$ be the unit vectors of $\Z^d$.
A \emph{box} is $V=\prod_{c=1}^d\{m_c,\dots,M_c\}$ with $M_c-m_c\ge2$ for all $c$; its \emph{vertex boundary} is $B=\{x\in V:\ x_c\in\{m_c,M_c\}\text{ for some }c\}$ and its interior is $\Vo=V\setminus B$.
More generally we allow a finite set $V\subset\Z^d$ with a set $B\subseteq V$ containing the inner vertex boundary $\din V=\{x\in V:\ x\text{ has a lattice neighbour outside }V\}$, and again put $\Vo=V\setminus B$; then every lattice neighbour of a point of $\Vo$ lies in $V$.
For a box, $\din V$ is the vertex boundary.
Let $E(V)$ be the set of lattice edges with both endpoints in $V$, and let $J=(J_e)_{e\in E(V)}$ be i.i.d.\ with law $\mu$.
For $\gamma\in\{-1,1\}^B$ the ground state $\sigma^\gamma=\sigma^\gamma[J]$ is the minimizer of
\[
H_V(\sigma)=-\sum_{xy\in E(V)}J_{xy}\sigma_x\sigma_y
\]
over $\sigma\in\{-1,1\}^V$ with $\sigma|_B=\gamma$.
Fix a \emph{bond} $\{i,j\}\subseteq\Vo$ with $j=i\pm e_b$, and let
\[
\Ev_V:=\big\{\sigma^\gamma_i\sigma^\gamma_j\ \text{is not the same for all}\ \gamma\in\{-1,1\}^B\big\}.
\]
For a box we define the \emph{parallel distance}
\[
\rp:=\min_{c\ne b}\ \min(i_c-m_c,\ M_c-i_c)\ \ge1 ,
\]
the distance from the bond to the nearest face of $V$ parallel to it (the faces $\{x_c=m_c\}$ and $\{x_c=M_c\}$ with $c\ne b$); both endpoints of the bond are at this distance, since $i_c=j_c$ for $c\ne b$.

\begin{lthm}{A}\label{thm:A}
Let $d\ge2$ and let $\mu$ be symmetric and atomless.
\begin{enumerate}
\item[(i)] For every box $V$ with its vertex boundary $B$ and every bond $\{i,j\}\subseteq\Vo$,
\[
\Pp(\Ev_V)\ \ge\ \frac1{8d(\rp+1)} .
\]
\item[(ii)] More generally, let $V\subset\Z^d$ be finite, let $B\subseteq V$ contain $\din V$, let $\{i,j\}\subseteq\Vo$ with $j=i\pm e_b$, and suppose that
\[
V\subseteq\{x\in\Z^d:\ s(x_c-i_c)\ge-\rho\}
\]
for some $c\ne b$, some $s\in\{-1,1\}$ and some integer $\rho$. Then $\Pp(\Ev_V)\ge1/(8d(\rho+1))$.
\end{enumerate}
\end{lthm}

In (ii), $\rho\ge1$ automatically, since the neighbour $i-se_c$ of $i\in\Vo$ lies in $V$.
Part (i) is the case of (ii) in which $c$ and $s$ attain $\rp$: if $\rp=i_c-m_c$ then $V\subseteq\{x_c-i_c\ge-\rp\}$, and if $\rp=M_c-i_c$ then $V\subseteq\{-(x_c-i_c)\ge-\rp\}$.
The symmetry of $\mu$ is used at one place, to say that reversing the signs of the couplings on a fixed set of edges does not change their law (Section~\ref{sec:method}); the absence of atoms gives uniqueness of ground states.
Gaussian couplings are covered.
That Chatterjee's argument for the centred bond needs only a symmetric atomless law was noted in \cite[\S6.6, p.~69]{Rev} and \cite[\S1.3, p.~5]{P2}.

\begin{corollary}\label{cor:A}
Let $\mu$, $V$ and $\{i,j\}$ be as in Theorem~\ref{thm:A}\textup{(i)}, and let $r\ge1$ be the graph distance from $\{i,j\}$ to $B$.
\begin{enumerate}
\item[(a)] If $\rp\le Kr$ for some $K\ge1$, then $\Pp(\Ev_V)\ge1/(8d(Kr+1))\ge1/(16dKr)$. In particular, if a face of $V$ nearest to the bond is parallel to it, then $\rp=r$ and $\Pp(\Ev_V)\ge1/(8d(r+1))$.
\item[(b)] If $M_c-m_c\le L$ for every $c\ne b$, then $\Pp(\Ev_V)\ge1/(4d(L+2))$. This applies to every interior bond of a cube of side $L$ \textup{(}$M_c-m_c=L$ for all $c$\textup{)}, in particular to the bond at the centre of the cube in \cite[Thm.~7]{Ch}, and
\[
\frac1{4d(L+2)}>\frac1{32L}\quad\Longleftrightarrow\quad(8-d)L>2d ,
\]
which holds for $d=2$ and every $L\ge2$, and for $3\le d\le7$ and every $L>2d/(8-d)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is Theorem~\ref{thm:A}(i) with $\rp\le Kr$, together with $Kr+1\le2Kr$.
(b) For $c\ne b$, $\min(i_c-m_c,M_c-i_c)\le(M_c-m_c)/2\le L/2$, so $\rp\le L/2$ and $8d(\rp+1)\le4d(L+2)$. Finally $4d(L+2)<32L$ if and only if $8d<(32-4d)L$.
\end{proof}

Theorem~\ref{thm:A} does not give order $1/r$ when every parallel face is much farther than the nearest face (Section~\ref{sec:open}).

\subsection{The method and its limit}\label{sec:method-intro}

Chatterjee's proof \cite[\S2.7, pp.~23--25]{Ch} works in a large periodic cube.
It reverses the signs of the couplings on one half of the edge boundary $\partial U$ of a cube $U$ around the origin, and then on the other half.
Reversing the signs on all of $\partial U$ is a gauge transformation, which reverses $\sigma_0\sigma_k$ for a point $k$ outside $U$.
Two paths from $0$ to $k$ are used, each far from one half of $\partial U$.
The product $\sigma_0\sigma_k$ changes at one of the two steps, and then some edge of the corresponding path changes its spin product; that change witnesses the boundary sensitivity of a box of the same size around that edge, which contains no reversed coupling.
A union bound over the edges of the two paths gives $1/(32L)$.
We abstract this argument as follows.

For a finite set $V$ let $\delta(V):=\max_c\big(\max_{x\in V}x_c-\min_{x\in V}x_c\big)$.
An \emph{ambient graph} $\Gamma$ is either a box $Q\subset\Z^d$ with all lattice edges between its vertices (the free boundary condition), or the torus $T_n=(\Z/n\Z)^d$ with $n>\delta(V)$.
A \emph{lattice isometry} is a map $x\mapsto w+Ox$ with $w\in\Z^d$ and $O$ a signed permutation matrix.
A \emph{copy of $V$ in $\Gamma$} is a map $g=\pi\circ\tilde g|_V$, where $\tilde g$ is a lattice isometry and $\pi$ is the identity of $\Z^d$ when $\Gamma=Q$ (and then we require $\tilde g(V)\subseteq Q$), or the quotient map $\Z^d\to T_n$ when $\Gamma=T_n$.
For $U\subseteq\Gamma$ let $\partial_\Gamma U$ be the set of edges of $\Gamma$ with exactly one endpoint in $U$, and let $\symd$ denote symmetric difference.

\begin{definition}[Flip-and-path scheme]\label{def:scheme}
Let $(V,B)$ and the bond $\{i,j\}\subseteq\Vo$ be as in Section~\ref{sec:main}, and let $\Gamma$ be an ambient graph.
A \emph{flip-and-path scheme} on $\Gamma$ consists of an integer $m\ge1$, sets $U\subseteq\Gamma$, $S_1,\dots,S_m\subseteq E(\Gamma)$, $A\subseteq\Gamma$, $G_1,\dots,G_m\subseteq E(\Gamma)$, and, for each $t$ and each $e\in G_t$, a copy $g_{t,e}$ of $V$ in $\Gamma$, such that:
\begin{enumerate}
\item[(S1)] $S_1\symd\cdots\symd S_m=\partial_\Gamma U$;
\item[(S2)] $|A\cap U|$ is odd;
\item[(S3)] for each $t$, every connected component of the graph $(\Gamma,G_t)$, with vertex set $\Gamma$ and edge set $G_t$, contains an even number of points of $A$;
\item[(S4)] $g_{t,e}(\{i,j\})=e$;
\item[(S5)] no edge of $S_t$ has an endpoint in $g_{t,e}(\Vo)$.
\end{enumerate}
Its \emph{cost} is $N:=\sum_{t=1}^m|G_t|$.
\end{definition}

In words: the couplings on $\partial_\Gamma U$ are reversed in $m$ steps, step $t$ reversing those on $S_t$; the parity set $A$ detects the resulting gauge flip of $U$; $G_t$ is where the effect of step $t$ is looked for; and $g_{t,e}$ is a copy of $V$ around $e$ whose interior step $t$ does not touch.

\begin{proposition}\label{prop:method}
Let $\mu$ be symmetric and atomless.
If a flip-and-path scheme of cost $N$ exists for $(V,B)$ and $\{i,j\}$ on some ambient graph, then $\Pp(\Ev_V)\ge1/N$.
\end{proposition}

The argument of \cite[\S2.7]{Ch} is in substance the case $m=2$, $A=\{0,k\}$, with $G_1,G_2$ the edge sets of two paths from $0$ to $k$.
Theorem~\ref{thm:A} follows from Proposition~\ref{prop:method} and an explicit scheme of cost $8d(\rho+1)$ (Section~\ref{sec:A}, Figure~\ref{fig:scheme}): $U$ is the cube $\{-\rho-1,\dots,\rho+1\}^d$, the pieces $S_t$ are its $2d$ faces, $A=\{0,k\}$ with $k=-(2\rho+2)(e_1+e_2)$, and each $G_t$ is one of two L-shaped paths from $0$ to $k$ of length $4(\rho+1)$.
The copies $g_{t,e}$ are rotated and reflected images of $V$: the bond is mapped to a path edge of either direction, and the half-space of Theorem~\ref{thm:A}(ii) is turned so that its boundary hyperplane separates the copy from the face $S_t$ (Lemma~\ref{lem:copies}).

\begin{lthm}{B}\label{thm:B}
Let $d\ge2$, let $V$ be a box with its vertex boundary $B$ and let $\{i,j\}\subseteq\Vo$ be a bond.
Every flip-and-path scheme for $(V,B)$ and $\{i,j\}$, on any ambient graph, has cost $N\ge\rp$.
\end{lthm}

So the best bound that Proposition~\ref{prop:method} can give lies between $1/(8d(\rp+1))$ and $1/\rp$: for fixed $d$, the power of the method is of order $1/\rp$.
The mechanism behind Theorem~\ref{thm:B} is that every copy of $V$ placed on an edge $e$ contains the slab of transverse half-width $\rp-1$ around $e$ (Lemma~\ref{lem:slab}), so by (S5) the piece $S_t$ avoids that slab around every edge of $G_t$; if all the $G_t$ together have fewer than $\rp$ edges, a parity count along lexicographic lattice paths shows that $|A\cap U|$ would be even.
Theorem~\ref{thm:B} concerns schemes in the sense of Definition~\ref{def:scheme}; it says nothing about arguments that use other ambient graphs, witness regions that are not isometric copies of $V$, or resampling of couplings instead of sign reversal.

\subsection{Strips}\label{sec:strips-intro}

On strips, whose long sides carry no boundary condition, a bound of order $1/r$ fails in general position.
This includes a column edge whose nearer end column, a face parallel to it, is at distance $r$; for Gaussian couplings in a box of $\Z^2$ with boundary values on every side, Theorem~\ref{thm:A} gives such an edge order $1/r$.
So the boundary values on the long sides cannot be dropped from Theorem~\ref{thm:A}.
Let $\Lambda$ be a finite connected graph and consider the strip $\Sb=\Z\times\Lambda$ of \cite{P2}, with horizontal edges $\{(x,v),(x+1,v)\}$, column edges $\{(x,u),(x,v)\}$ for $uv\in E(\Lambda)$, and columns $C_x=\{x\}\times\Lambda$.
The couplings are i.i.d.\ with law $\mu$, and we assume \cite[\S1.1, p.~2]{P2}
\begin{itemize}
\item[\hG] $\mu$ has a density $g$ with $g\le g_{\max}$ on $\R$ and $g\ge g_{\min}>0$ on $[-\delta_0,\delta_0]$, for some constants $g_{\max},g_{\min},\delta_0>0$.
\end{itemize}
For a box $V=\{x_1,\dots,x_2\}\times\Lambda$ with end columns $B=C_{x_1}\cup C_{x_2}$ and an end condition $\gamma\in\{-1,1\}^B$, let $\sigma^\gamma$ be the ground state on $V$ with $\sigma^\gamma|_B=\gamma$; it is almost surely unique \cite[Lemma~2.1, p.~8]{P2}.
For an edge $e=xy$ of $V$ let $\Ev_V(e)$ be the event that $\sigma^\gamma_x\sigma^\gamma_y$ is not the same for all $\gamma$, and let $x_e$ be the column of the left endpoint of $e$ (the column of $e$ if $e$ is a column edge).
Since $J_e\ne0$ almost surely, $\Ev_V(e)$ is the event of \cite[Thm.~B, p.~3]{P2} that the satisfaction of $e$ depends on the end condition; it is the strip analogue of the event $\Ev_V$ of Theorem~\ref{thm:A}, except that the long sides of the strip carry no boundary condition.

\begin{lthm}{C}\label{thm:C}
Let $\Lambda$ be a finite connected graph and assume \hG.
There are constants $c,C>0$, depending only on $\mu$ and $\Lambda$, such that for every box $V=\{x_1,\dots,x_2\}\times\Lambda$ with end columns $B$ and every edge $e$ of $V$,
\[
\Pp(\Ev_V(e))\ \le\ Ce^{-cr}+\frac CR,\qquad r:=\min(x_e-x_1,\ x_2-x_e),\quad R:=\max(x_e-x_1,\ x_2-x_e).
\]
In particular, if $x_2-x_e=(x_e-x_1)^2$, so that $R=r^2$, then $r\,\Pp(\Ev_V(e))\to0$ as $r\to\infty$: on strips there is no constant $c_0>0$ with $\Pp(\Ev_V(e))\ge c_0/r$ for all boxes and all edges at distance $r$ from the nearer end.
\end{lthm}

For a horizontal edge at the centre, $r=R=L$, and under \hG\ the sensitivity is of order exactly $1/L$ \cite[Thm.~B(ii), p.~3]{P2}; for symmetric atomless laws Chatterjee's argument run on a ring gives $1/(384L)$ for that edge \cite[Thm.~B(iii), p.~3]{P2}.
Theorem~\ref{thm:C} shows that this order does not extend to general position on strips.
The proof is the weakest-link argument of \cite{P2}, whose heuristic is that of Carter, Bray and Moore \cite{CBM}: the domain wall forced by a change of end condition sits at the weakest of order $R$ independent segments, and it reaches a given edge with probability of order $1/R$.
Theorem~\ref{thm:C} says nothing about boxes of $\Z^d$ with boundary values on every face.
For such a box of cross-section $\{0,\dots,w\}^{d-1}$ and a bond parallel to the long direction, $\rp\le w/2$, and, for symmetric atomless $\mu$, Corollary~\ref{cor:A}(b) gives $\Pp(\Ev_V)\ge1/(4d(w+2))$ uniformly in the length.

\subsection{An open problem}\label{sec:open}

\begin{problem}[Perpendicular bonds]\label{prob:perp}
Let $d\ge2$ and let $\mu$ be symmetric and atomless, for instance Gaussian.
Is there $c_0=c_0(d,\mu)>0$ such that $\Pp(\Ev_V)\ge c_0/r$ for every box $V$ and every bond $\{i,j\}\subseteq\Vo$ at distance $r$ from $B$?
\end{problem}

By Corollary~\ref{cor:A}(a) the answer is yes, with $c_0=1/(16dK)$, for all bonds with $\rp\le Kr$.
The open case is a bond whose nearest face is perpendicular to it while every face parallel to it is at distance $\rp\gg r$.
By Theorem~\ref{thm:B}, flip-and-path schemes give at most $1/\rp$ there, so an answer needs another idea; by Theorem~\ref{thm:C}, the corresponding statement fails on strips.
We also do not know whether Theorem~\ref{thm:A} holds for atomless laws that are not symmetric.

\subsection{Organization}

Section~\ref{sec:prelim} collects uniqueness of ground states, the copies of Lemma~\ref{lem:copies}, and the restriction lemma that turns a change of a bond product into the event $\Ev_V$ for a copy.
Section~\ref{sec:method} proves Proposition~\ref{prop:method}, Section~\ref{sec:A} constructs the scheme behind Theorem~\ref{thm:A}, Section~\ref{sec:B} proves Theorem~\ref{thm:B}, and Section~\ref{sec:strips} proves Theorem~\ref{thm:C} from the results of \cite{P2}.

\section{Preliminaries}\label{sec:prelim}

Throughout, $V\subset\Z^d$ is finite and $B\subseteq V$ contains $\din V$, with $\Vo\ne\emptyset$, as in Section~\ref{sec:main}, and $\{i,j\}\subseteq\Vo$ is a bond with $j-i=\varepsilon e_b$, $\varepsilon\in\{-1,1\}$.
For a configuration $\sigma$ and an edge $e=xy$ we write $\sigma_e:=\sigma_x\sigma_y$.
Let $\Eo(V)\subseteq E(V)$ be the set of edges with at least one endpoint in $\Vo$.

\subsection{Uniqueness}

\begin{lemma}[Uniqueness]\label{lem:unique}
Let $\mu$ be atomless.
\begin{enumerate}
\item[(a)] Almost surely, for every $\gamma\in\{-1,1\}^B$ the minimizer $\sigma^\gamma$ of $H_V$ with $\sigma|_B=\gamma$ is unique.
\item[(b)] Let $\Gamma$ be an ambient graph with i.i.d.\ couplings $K=(K_e)_{e\in E(\Gamma)}$ of law $\mu$. Almost surely the minimizer of $H_\Gamma^K(\sigma)=-\sum_{e\in E(\Gamma)}K_e\sigma_e$ over $\sigma\in\{-1,1\}^\Gamma$ is unique up to a global sign.
\item[(c)] For each $\gamma$, the set of minimizers of $H_V$ with $\sigma|_B=\gamma$ depends on $J$ only through $(J_e)_{e\in\Eo(V)}$. Hence so does the event $\Ev_V$, which is defined on the event of \textup{(a)}.
\end{enumerate}
\end{lemma}

\begin{proof}
This is the standard observation of \cite[p.~3]{Ch}, stated there when $V\setminus B$ is connected; the argument below does not need this.
(a) Let $\sigma\ne\sigma'$ agree on $B$ and let $D=\{x:\sigma_x\ne\sigma'_x\}\subseteq\Vo$, a nonempty finite set.
Its lattice edge boundary is nonempty, and it is contained in $E(V)$ because every neighbour of a point of $\Vo$ lies in $V$.
On these edges $\sigma'_e=-\sigma_e$, and on all other edges $\sigma'_e=\sigma_e$, so $H_V(\sigma')-H_V(\sigma)=2\sum_{e\in\partial D}J_e\sigma_e$.
This is a nontrivial combination with coefficients $\pm2$ of distinct independent atomless variables; conditionally on all but one of them it vanishes for at most one value of the remaining one, so it vanishes with probability $0$.
There are finitely many triples $(\gamma,\sigma,\sigma')$.
(b) is the same, with $\sigma'\ne\pm\sigma$: then $D$ is a nonempty proper subset of the connected graph $\Gamma$, and $\partial_\Gamma D\ne\emptyset$.
(c) An edge of $E(V)\setminus\Eo(V)$ has both endpoints in $B$, so for fixed $\gamma$ its term in $H_V$ is a constant.
\end{proof}

\subsection{Copies}

\begin{lemma}[Copies in a half-space]\label{lem:copies}
Suppose that $V\subseteq\{x:\ s_0(x_{c_0}-i_{c_0})\ge-\rho\}$ for some $c_0\ne b$, $s_0\in\{-1,1\}$ and integer $\rho$.
Let $e'=\{u,u+e_a\}$ be a lattice edge, $c\ne a$ and $s\in\{-1,1\}$.
Then there is a lattice isometry $g(x)=u+O(x-i)$ with $g(\{i,j\})=e'$ and
\[
g(V)\subseteq\{y\in\Z^d:\ s(y_c-u_c)\ge-\rho\}.
\]
\end{lemma}

\begin{proof}
Since $b\ne c_0$ and $a\ne c$, there is a signed permutation matrix $O$ with $Oe_b=\varepsilon e_a$ and $Oe_{c_0}=ss_0e_c$ (map the remaining $d-2$ basis vectors bijectively onto the remaining ones, with sign $+$).
Then $g(i)=u$ and $g(j)=u+\varepsilon Oe_b=u+e_a$.
The only basis vector that $O$ maps to $\pm e_c$ is $e_{c_0}$, so the $c$-th coordinate of $O(x-i)$ is $ss_0(x_{c_0}-i_{c_0})$, and for $x\in V$,
\[
s\big(g(x)_c-u_c\big)=s\cdot ss_0(x_{c_0}-i_{c_0})=s_0(x_{c_0}-i_{c_0})\ge-\rho.\qedhere
\]
\end{proof}

\begin{lemma}[Copies are embedded]\label{lem:embed}
Let $g$ be a copy of $V$ in an ambient graph $\Gamma$. Then:
\begin{enumerate}
\item[(W1)] $g$ is injective, it maps every edge of $E(V)$ to an edge of $\Gamma$, and distinct edges to distinct edges;
\item[(W2)] every edge of $\Gamma$ with an endpoint in $g(\Vo)$ is $g(e)$ for some $e\in\Eo(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A lattice isometry $\tilde g$ is a graph automorphism of $\Z^d$, so for $\Gamma=Q$ both claims follow from $\tilde g(V)\subseteq Q$ and from the fact that every lattice neighbour of $\tilde g(x)$, $x\in\Vo$, is $\tilde g(x')$ for a neighbour $x'\in V$ of $x$.
For $\Gamma=T_n$, the extent of $\tilde g(V)$ in each coordinate is the extent of $V$ in some coordinate, hence at most $\delta(V)<n$; two points of $\tilde g(V)$ with the same image under $\pi$ would differ by a nonzero multiple of $n$ in some coordinate, so $\pi$ is injective on $\tilde g(V)$.
Since $n>\delta(V)\ge2$, the torus is a simple $2d$-regular graph, $\pi$ maps lattice edges to torus edges, and the $2d$ torus edges at $\pi(y)$ are the images of the $2d$ lattice edges at $y$. For $y=\tilde g(x)$ with $x\in\Vo$ these lattice edges are images of the edges of $V$ at $x$, which lie in $\Eo(V)$.
\end{proof}

\subsection{Restriction and witnesses}

For a copy $g$ of $V$ in $\Gamma$ and $K\in\R^{E(\Gamma)}$, let $g^*K\in\R^{E(V)}$ be the pulled-back couplings, $(g^*K)_{xy}:=K_{g(x)g(y)}$.
If $K$ is i.i.d.\ with law $\mu$, then so is $g^*K$, by (W1).
The following lemma is the observation behind \cite[\S2.7, p.~24]{Ch}: a change of a bond product in the ambient graph, caused by couplings outside a box, is a change of boundary values for that box.

\begin{lemma}[Restriction]\label{lem:restrict}
Let $g$ be a copy of $V$ in an ambient graph $\Gamma$.
\begin{enumerate}
\item[(a)] If $\sigma$ minimizes $H_\Gamma^K$, then $\sigma\circ g$ minimizes $H_V^{g^*K}$ among all $\tau\in\{-1,1\}^V$ with $\tau|_B=(\sigma\circ g)|_B$.
\item[(b)] Let $K,K'\in\R^{E(\Gamma)}$ agree on every edge with an endpoint in $g(\Vo)$, let $\sigma,\sigma'$ minimize $H_\Gamma^K$ and $H_\Gamma^{K'}$, and suppose that for the couplings $g^*K$ the minimizers on $(V,B)$ are unique for every boundary condition. If $\sigma_u\sigma_v\ne\sigma'_u\sigma'_v$ for $\{u,v\}=g(\{i,j\})$, then $g^*K\in\Ev_V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\tau$ agree with $\sigma\circ g$ on $B$, and let $\tilde\sigma$ equal $\tau\circ g^{-1}$ on $g(V)$ and $\sigma$ elsewhere; on $g(B)$ the two prescriptions agree.
Edges of $\Gamma$ without an endpoint in $g(\Vo)$ have the same term in $H_\Gamma^K(\tilde\sigma)$ and $H_\Gamma^K(\sigma)$.
By (W2) the other edges are the images $g(e)$, $e\in\Eo(V)$, each counted once by (W1), with terms $-K_{g(e)}\tau_e$ and $-K_{g(e)}(\sigma\circ g)_e$.
The edges of $E(V)\setminus\Eo(V)$ have both endpoints in $B$, where $\tau=\sigma\circ g$. Hence
\[
0\le H_\Gamma^K(\tilde\sigma)-H_\Gamma^K(\sigma)=H_V^{g^*K}(\tau)-H_V^{g^*K}(\sigma\circ g).
\]
(b) Let $\gamma=(\sigma\circ g)|_B$ and $\gamma'=(\sigma'\circ g)|_B$.
By (a) and uniqueness, $\sigma\circ g=\sigma^\gamma[g^*K]$, and $\sigma'\circ g$ minimizes $H_V^{g^*K'}$ with boundary values $\gamma'$.
An edge $e\in\Eo(V)$ has an endpoint $x\in\Vo$, and $g(e)$ has the endpoint $g(x)\in g(\Vo)$; so $g^*K$ and $g^*K'$ agree on $\Eo(V)$, and by Lemma~\ref{lem:unique}(c), $\sigma'\circ g=\sigma^{\gamma'}[g^*K]$.
Therefore $\sigma^\gamma_i\sigma^\gamma_j=\sigma_u\sigma_v\ne\sigma'_u\sigma'_v=\sigma^{\gamma'}_i\sigma^{\gamma'}_j$ for the couplings $g^*K$.
\end{proof}

\section{Flip-and-path schemes: proof of Proposition~\ref*{prop:method}}\label{sec:method}

We follow \cite[\S2.7]{Ch}, with $m$ pieces instead of two and a general parity set $A$.

\begin{proof}[Proof of Proposition~\ref{prop:method}]
Let $K=(K_e)_{e\in E(\Gamma)}$ be i.i.d.\ with law $\mu$.
For $0\le t\le m$ let $\Sigma_t:=S_1\symd\cdots\symd S_t$ ($\Sigma_0=\emptyset$), and let $K^t$ equal $-K_e$ on $e\in\Sigma_t$ and $K_e$ elsewhere.
Since $\mu$ is symmetric and $\Sigma_t$ is deterministic, each $K^t$ is i.i.d.\ with law $\mu$; by Lemma~\ref{lem:unique}(b), almost surely each $H_\Gamma^{K^t}$ has a minimizer $\sigma^t$, unique up to sign.
Consecutive couplings differ exactly on $\Sigma_{t-1}\symd\Sigma_t=S_t$.

\emph{Gauge.}
By (S1), $K^m$ is $K$ with the signs reversed on $\partial_\Gamma U$.
Let $\theta\sigma:=(-1)^{\1_U}\sigma$. For every edge $xy$, $(-1)^{\1_U(x)+\1_U(y)}=-1$ exactly when $xy\in\partial_\Gamma U$, so $K^m_{xy}(\theta\sigma)_x(\theta\sigma)_y=K_{xy}\sigma_x\sigma_y$ and $H_\Gamma^{K^m}(\theta\sigma)=H_\Gamma^K(\sigma)$.
As $\theta$ is a bijection, $\sigma^m=\pm\theta\sigma^0$.

\emph{Parity.}
The components of $(\Gamma,G_1)$ partition $\Gamma$, so by (S3) $|A|$ is even, and the product $\prod_{x\in A}\sigma^{t-1}_x\sigma^t_x$ does not depend on the choice of signs of the minimizers.
By the gauge identity and (S2),
\[
\prod_{t=1}^m\ \prod_{x\in A}\sigma^{t-1}_x\sigma^t_x=\prod_{x\in A}\sigma^0_x\sigma^m_x=(\pm1)^{|A|}(-1)^{|A\cap U|}=-1 .
\]
Hence there is $t$ with $\prod_{x\in A}\tau_x=-1$, where $\tau:=\sigma^{t-1}\sigma^t$ (sitewise product).
If $\tau_u\tau_v=1$ for every edge $uv\in G_t$, then $\tau$ is constant on each component $C$ of $(\Gamma,G_t)$, and $\prod_{x\in A\cap C}\tau_x=1$ because $|A\cap C|$ is even by (S3); multiplying over the components gives $\prod_{x\in A}\tau_x=1$, a contradiction.
So some $e=\{u,v\}\in G_t$ has $\sigma^{t-1}_u\sigma^{t-1}_v\ne\sigma^t_u\sigma^t_v$.

\emph{Witness.}
$K^{t-1}$ and $K^t$ differ only on $S_t$, and by (S5) no edge of $S_t$ has an endpoint in $g_{t,e}(\Vo)$.
By (S4) and Lemma~\ref{lem:restrict}(b), applied with $K^{t-1},K^t$ (the uniqueness hypothesis holds almost surely, since $g_{t,e}^*K^{t-1}$ is i.i.d.\ with law $\mu$), $g_{t,e}^*K^{t-1}\in\Ev_V$.
We have shown that almost surely
\[
1\ \le\ \sum_{t=1}^m\sum_{e\in G_t}\1\{g_{t,e}^*K^{t-1}\in\Ev_V\}.
\]
Each $g_{t,e}^*K^{t-1}$ is i.i.d.\ with law $\mu$, so each indicator has expectation $\Pp(\Ev_V)$, and taking expectations gives $1\le N\,\Pp(\Ev_V)$.
\end{proof}

\section{The construction: proof of Theorem~\ref*{thm:A}}\label{sec:A}

Let $(V,B)$, $\{i,j\}$, $c_0:=c$, $s_0:=s$ and $\rho\ge1$ be as in Theorem~\ref{thm:A}(ii); part (i) is a special case, as explained after the theorem.
By Proposition~\ref{prop:method} it suffices to construct a flip-and-path scheme of cost $8d(\rho+1)$.
Put
\[
h:=\rho+1,\qquad D:=2h=2\rho+2,\qquad U:=\{-h,\dots,h\}^d,\qquad k:=-D(e_1+e_2).
\]

\begin{figure}[!b]
\centering
\begin{tikzpicture}[x=0.72cm,y=0.72cm,line width=0.5pt]
\fill[gray!8] (-6,-5) rectangle (-3,-1);
\foreach \x in {-6,...,3} \foreach \y in {-5,...,3} \fill[gray!70] (\x,\y) circle (0.05);
\fill[gray!22] (-2.25,-2.25) rectangle (2.25,2.25);
\foreach \x in {-2,...,2} \foreach \y in {-2,...,2} \fill[gray!70] (\x,\y) circle (0.05);
\draw[densely dashed,line width=0.7pt] (-6,-5) rectangle (-3,-1);
\foreach \y in {-2,...,2} {
  \draw[teal!70!black,line width=1.5pt] (2,\y) -- (3,\y);
  \draw[teal!70!black,line width=1.5pt] (-2,\y) -- (-3,\y);}
\foreach \x in {-2,...,2} {
  \draw[blue!70!black,line width=1.5pt] (\x,2) -- (\x,3);
  \draw[blue!70!black,line width=1.5pt] (\x,-2) -- (\x,-3);}
\draw[blue!70!black,line width=0.8pt] (0,0.08) -- (-4.08,0.08) -- (-4.08,-4);
\draw[teal!70!black,line width=0.8pt] (0.08,0) -- (0.08,-4.08) -- (-4,-4.08);
\draw[line width=2.4pt] (-4,-3) -- (-4,-2);
\fill (0,0) circle (0.11); \fill (-4,-4) circle (0.11);
\node[above right] at (0,0) {\footnotesize$0$};
\node[below left] at (-4,-4) {\footnotesize$k$};
\node at (1.2,1.25) {\footnotesize$U$};
\node[right] at (3,0.5) {\footnotesize$F_{1,+}$};
\node[above] at (0.5,3) {\footnotesize$F_{2,+}$};
\node[blue!70!black,above left] at (-4.1,0.1) {\footnotesize$P^{(1)}$};
\node[teal!70!black,right] at (0.1,-3.6) {\footnotesize$P^{(2)}$};
\node at (-5.1,-1.55) {\footnotesize$g(V)$};
\node[right] at (-3.95,-2.5) {\footnotesize$e'$};
\end{tikzpicture}
\caption{The scheme of Theorem~\ref{thm:A} for $d=2$ and $\rho=1$, so $h=2$ and $D=4$. Shaded: $U=\{-2,\dots,2\}^2$; thick: the edges of its four faces. The faces $F_{2,\pm}$ (vertical edges, blue) are reversed with the path $P^{(1)}$ (blue), and the faces $F_{1,\pm}$ (horizontal edges, teal) with $P^{(2)}$ (teal); both paths run from $0$ to $k=(-4,-4)$. The dashed rectangle is a copy $g(V)$ of a box whose bond is at distance $\rho=1$ from a parallel face, placed on the edge $e'$ of the second leg of $P^{(1)}$. It lies in the half-plane $\{x_1\le-3\}$ and so meets no edge of $F_{2,\pm}$, whose endpoints lie in $\{x_1\ge-2\}$. It does meet $F_{1,-}$, whose reversal is followed along $P^{(2)}$ instead.}
\label{fig:scheme}
\end{figure}

\emph{Faces.}
For $1\le c\le d$ and $\eta\in\{-1,1\}$ let $F_{c,\eta}$ be the set of the lattice edges $\{x,x+\eta e_c\}$ with $x\in U$ and $x_c=\eta h$.
An edge with exactly one endpoint $x$ in $U$ has the form $\{x,x+\eta e_c\}$ with $x+\eta e_c\notin U$, that is, $x_c=\eta h$; so $\partial U$ is the disjoint union of the $2d$ faces $F_{c,\eta}$.
Every endpoint $x$ of an edge of $F_{c,\eta}$ satisfies
\begin{equation}\label{eq:face}
\eta x_c\in\{h,h+1\}\qquad\text{and}\qquad|x_{c'}|\le h\ \text{ for all }c'\ne c .
\end{equation}

\emph{Paths.}
Let $P^{(1)}$ be the lattice path from $0$ to $-De_1$ and then to $k$, and $P^{(2)}$ the path from $0$ to $-De_2$ and then to $k$; we use the same symbols for their edge sets.
Each is a simple path with $2D=4h$ edges.
We call the two straight pieces of each path its first and second leg (Figure~\ref{fig:scheme}).

\emph{The scheme.}
Let $S_1,\dots,S_{2d}$ be the faces $F_{c,\eta}$ in any order, and for the piece $S_t=F_{c,\eta}$ let $G_t:=P^{(2)}$ if $c=1$ and $G_t:=P^{(1)}$ if $c\ge2$.
Let $A:=\{0,k\}$.
Take the ambient box $Q=\{-N_0,\dots,N_0\}^d$ with $N_0:=2h+\delta(V)$; it contains $U$, all face edges, both paths, and, as we check below, all copies.

(S1) holds since the faces are disjoint with union $\partial_QU=\partial U$ ($N_0\ge h+1$).
(S2): $0\in U$ and $k\notin U$ because $|k_1|=2h>h$, so $|A\cap U|=1$.
(S3): the components of $(Q,G_t)$ are the vertex set of a simple path from $0$ to $k$, containing both points of $A$, and singletons not in $A$.
The cost is $\sum_t|G_t|=2d\cdot4h=8d(\rho+1)$.

\begin{lemma}[Separation]\label{lem:sep}
Let $S_t=F_{c,\eta}$ and let $e'=\{u',u'+e_a\}$ be an edge of $G_t$. There are $c'\ne a$ and $s'\in\{-1,1\}$ such that every endpoint $x$ of every edge of $S_t$ satisfies $s'(x_{c'}-u'_{c'})\le-h$.
\end{lemma}

\begin{proof}
The legs of $P^{(1)}$ consist of the edges with lower endpoint $u'=-ne_1$, $a=1$ ($1\le n\le D$), and $u'=-De_1-ne_2$, $a=2$ ($1\le n\le D$); those of $P^{(2)}$ are obtained by exchanging $e_1$ and $e_2$.
In each case below the bound follows from \eqref{eq:face}.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llllll}
piece & path & leg & $u'$ & $(c',s')$ & $s'(x_{c'}-u'_{c'})$\\\hline
$F_{c,\eta}$, $c\ge3$ & $P^{(1)}$ & both, $a\in\{1,2\}$ & $u'_c=0$ & $(c,-\eta)$ & $-\eta x_c\le-h$\\
$F_{2,\eta}$ & $P^{(1)}$ & first, $a=1$ & $u'_2=0$ & $(2,-\eta)$ & $-\eta x_2\le-h$\\
$F_{2,\eta}$ & $P^{(1)}$ & second, $a=2$ & $u'_1=-2h$ & $(1,-1)$ & $-x_1-2h\le-h$\\
$F_{1,\eta}$ & $P^{(2)}$ & first, $a=2$ & $u'_1=0$ & $(1,-\eta)$ & $-\eta x_1\le-h$\\
$F_{1,\eta}$ & $P^{(2)}$ & second, $a=1$ & $u'_2=-2h$ & $(2,-1)$ & $-x_2-2h\le-h$
\end{tabular}
\end{center}
In the third and fifth rows we used $x_1\ge-h$, respectively $x_2\ge-h$, which holds by \eqref{eq:face} since $c=2$, respectively $c=1$.
\end{proof}

\emph{The copies.}
For $e'=\{u',u'+e_a\}\in G_t$ take $c',s'$ from Lemma~\ref{lem:sep} and let $g_{t,e'}$ be the lattice isometry of Lemma~\ref{lem:copies} for $e'$, $c'$ and $s'$.
Then (S4) holds, and $g_{t,e'}(V)\subseteq\{y:\ s'(y_{c'}-u'_{c'})\ge-\rho\}$, while every endpoint of an edge of $S_t$ satisfies $s'(x_{c'}-u'_{c'})\le-h<-\rho$.
So no edge of $S_t$ has an endpoint in $g_{t,e'}(V)$, which gives (S5).
Finally, for $y=g_{t,e'}(x)$, $x\in V$, we have $|y-u'|_\infty=|x-i|_\infty\le\delta(V)$ and $|u'|_\infty\le2h$, so $g_{t,e'}(V)\subseteq Q$ and $g_{t,e'}$ is a copy of $V$ in $Q$.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The data above form a flip-and-path scheme of cost $8d(\rho+1)$ on $Q$, and Proposition~\ref{prop:method} gives $\Pp(\Ev_V)\ge1/(8d(\rho+1))$.
\end{proof}

\begin{remark}
In Lemma~\ref{lem:sep} the half-side $h=\rho+1$ is used on the first legs, and on both legs for the faces $F_{c,\pm}$ with $c\ge3$, while the length $D=2h$ is used on the second legs for the other faces: on the second leg of $P^{(1)}$ the copies lie in $\{x_1\le-D+\rho\}$, which must avoid the endpoints of the edges of $F_{2,\pm}$, some of which have $x_1=-h$.
The pairing of faces with paths cannot be exchanged: $P^{(1)}$ contains the edge $\{-he_1,-(h+1)e_1\}$ of $F_{1,-}$, and a copy placed on an edge contains both of its endpoints in $g(\Vo)$, so (S5) would fail if $F_{1,-}$ were paired with $P^{(1)}$; likewise $P^{(2)}$ contains an edge of $F_{2,-}$.
\end{remark}

\section{The limit of the method: proof of Theorem~\ref*{thm:B}}\label{sec:B}

Throughout this section $V=\prod_c\{m_c,\dots,M_c\}$ is a box with its vertex boundary, and $\{i,j\}\subseteq\Vo$ with $j=i+\varepsilon e_b$.
Two geometric facts drive the proof.
The first is that a copy of $V$ on an edge always contains a slab around that edge.
For a lattice edge $\{u,u+e_a\}$ let
\[
T(u,a):=\big\{x\in\Z^d:\ x_a\in\{u_a,u_a+1\},\ |x_c-u_c|\le\rp-1\ \text{for all }c\ne a\big\}.
\]

\begin{lemma}[Slab]\label{lem:slab}
For every lattice isometry $\tilde g$ with $\tilde g(\{i,j\})=\{u,u+e_a\}$, $T(u,a)\subseteq\tilde g(\Vo)$.
\end{lemma}

\begin{proof}
Write $\tilde g(x)=w+Ox$, let $p:=\tilde g^{-1}(u)\in\{i,j\}$ and let $q$ be the other endpoint of the bond, so $O(q-p)=e_a$ and $O^{-1}e_a=q-p=\pm e_b$.
For $c\ne a$, $O^{-1}e_c=\pm e_{c'}$ with $c'\ne b$.
For $x\in T(u,a)$,
\[
\tilde g^{-1}(x)=p+O^{-1}(x-u)=p+(x_a-u_a)(q-p)+\sum_{c\ne a}(x_c-u_c)\,O^{-1}e_c .
\]
The first two terms give $p$ or $q$, which lie in $\{i,j\}$; the sum changes only coordinates $c'\ne b$, each by at most $\rp-1$ in absolute value.
So $y:=\tilde g^{-1}(x)$ satisfies $y_b\in\{i_b,j_b\}$ and $|y_{c'}-i_{c'}|\le\rp-1$ for $c'\ne b$ (recall $i_{c'}=j_{c'}$).
By the definition of $\rp$, $m_{c'}<y_{c'}<M_{c'}$ for $c'\ne b$; and $m_b<i_b,j_b<M_b$ since $i,j\in\Vo$. Hence $y\in\Vo$.
\end{proof}

The second fact is a parity decomposition along lexicographic lattice paths.
Let $\Omega$ be a box with minimal corner $\omega$, say $\Omega=\prod_c\{\omega_c,\dots,\omega_c+n_c\}$, and let $E(\Omega)$ be the set of lattice edges with both endpoints in $\Omega$.
For $f\in E(\Omega)$ let $f^-$ denote its lower endpoint, so that $f=\{f^-,f^-+e_{a_f}\}$ for some direction $a_f$.
For $z\in\Omega$ the \emph{lexicographic path} $\lambda(z)$ runs from $\omega$ to $z$, increasing the first coordinate from $\omega_1$ to $z_1$, then the second from $\omega_2$ to $z_2$, and so on.
Its edges are the $f=\{f^-,f^-+e_{a_f}\}$ with
\begin{equation}\label{eq:lex}
f^-_c=z_c\ (c<a_f),\qquad f^-_c=\omega_c\ (c>a_f),\qquad \omega_{a_f}\le f^-_{a_f}\le z_{a_f}-1 .
\end{equation}
For $f\in E(\Omega)$ let $Z_f:=\{z\in\Omega:\ f\in\lambda(z)\}$.

\begin{lemma}[Crossing parity]\label{lem:lex}
Let $\tilde U\subseteq\Omega$, and let $\partial_\Omega\tilde U$ be the set of edges of $E(\Omega)$ with exactly one endpoint in $\tilde U$.
\begin{enumerate}
\item[(a)] For every $z\in\Omega$, $\1_{\tilde U}(z)\equiv\1_{\tilde U}(\omega)+\sum_{f\in\partial_\Omega\tilde U}\1_{Z_f}(z)\pmod 2$.
\item[(b)] If $y,y+e_a\in\Omega$, $f\in E(\Omega)$ and $\1_{Z_f}(y)\ne\1_{Z_f}(y+e_a)$, then $f^-_a\in\{y_a,y_a+1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Along $\lambda(z)$ the indicator of $\tilde U$ changes exactly across the edges of $\lambda(z)$ in $\partial_\Omega\tilde U$, and these are the $f\in\partial_\Omega\tilde U$ with $z\in Z_f$.
(b) Let $f=\{f^-,f^-+e_{a_f}\}$ and compare \eqref{eq:lex} for $z=y$ and $z=y+e_a$, which differ only in coordinate $a$.
If $a_f<a$, the conditions involve only coordinates $c\le a_f<a$ of $z$, so they agree.
If $a_f=a$, the conditions agree except $f^-_a\le y_a-1$ versus $f^-_a\le y_a$, which differ only if $f^-_a=y_a$.
If $a_f>a$, the conditions agree except $f^-_a=y_a$ versus $f^-_a=y_a+1$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:lex}(b) is where the lexicographic order matters: for other families of monotone paths from $\omega$ the separation can fail.
In $d=2$ with $\omega=0$, let the path to $(2,1)$ be $\to\to\uparrow$ and the path to $(3,1)$ be $\uparrow\to\to\to$; then $f=\{(0,0),(1,0)\}$ lies on the first path but not on the second, across the edge $\{(2,1),(3,1)\}$, while $f^-_1=0\notin\{2,3\}$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
We argue by contradiction: if $N\le\rp-1$, we find a connected piece of $G_1\cup\dots\cup G_m$ with odd parity (Step~1), lift it into a box of side at most $\rp-1$ (Step~2), write the parity of $|A\cap U|$ on that piece as a sum of crossing counts along lexicographic paths (Step~3), and show with the slab lemma that each count is even (Steps~4 and~5).
Fix a scheme on an ambient graph $\Gamma$, with projection $\pi$ as in the definition of copies.
First, $N\ge1$: if all $G_t$ were empty, every component of $(\Gamma,G_1)$ would be a single vertex, (S3) would force $A=\emptyset$, and (S2) would fail.
So we may assume $\rp\ge2$, and we suppose for contradiction that $N\le\rp-1$.
Let $G^*:=G_1\cup\dots\cup G_m$, so $|G^*|\le N\le\rp-1$.

\emph{Step 1: a component with odd parity.}
The components of $(\Gamma,G^*)$ partition $\Gamma$, so by (S2) some component $\mathcal K$ has $|A\cap U\cap\mathcal K|$ odd.
For each $t$, every component of $(\Gamma,G_t)$ is connected through edges of $G^*$, so it lies in a single component of $(\Gamma,G^*)$; hence the vertex set of $\mathcal K$ is a disjoint union of components of $(\Gamma,G_t)$, each containing an even number of points of $A$ by (S3).
$\mathcal K$ is connected and has at most $\rp-1$ edges.

\emph{Step 2: lifting $\mathcal K$ into a small box.}
We find an injective map $\kappa$ from the vertices of $\mathcal K$ to $\Z^d$ with $\pi\circ\kappa=\mathrm{id}$, which maps every edge of $\mathcal K$ to a lattice edge, and whose image lies in a box $\Omega=\prod_c\{\omega_c,\dots,\omega_c+n_c\}$ with $n_c\le\rp-1$ for all $c$; moreover $\Omega\subseteq Q$ if $\Gamma=Q$.
If $\Gamma=Q$, let $\kappa$ be the identity and $\Omega$ the smallest box containing $\mathcal K$; a connected graph with at most $\rp-1$ lattice edges spans at most $\rp-1$ in each coordinate.
If $\Gamma=T_n$, recall that $n>\delta(V)\ge2\rp$, because $M_c-m_c=(i_c-m_c)+(M_c-i_c)\ge2\rp$ for $c\ne b$.
Since $n\ge3$, a torus edge $\{p,p+e_a\}$ determines its direction $a$, so we can lift a spanning tree of $\mathcal K$ edge by edge from a root; the lift spans at most $\rp-1$ in each coordinate, and we let $\Omega$ be its smallest enclosing box.
As $n>\rp-1\ge n_c$, $\pi$ is injective on $\Omega$, so $\kappa$ is injective.
For any edge $\{y,z\}$ of $\mathcal K$, $\kappa(z)-\kappa(y)=\pm e_c+nv$ for some $v\in\Z^d$, and every coordinate of this difference has absolute value at most $\rp-1<n-1$; hence $v=0$ and $\kappa$ maps the edge to a lattice edge of $\Omega$.

\emph{Step 3: decomposition.}
Let $\tilde U:=\{z\in\Omega:\ \pi(z)\in U\}$.
For $f\in E(\Omega)$, $\pi(f)$ is an edge of $\Gamma$, and $f\in\partial_\Omega\tilde U$ if and only if $\pi(f)\in\partial_\Gamma U$.
By (S1), $\1\{\pi(f)\in\partial_\Gamma U\}\equiv\sum_t\1\{\pi(f)\in S_t\}\pmod2$.
Put $A_{\mathcal K}:=A\cap\mathcal K$ and $\tilde A:=\kappa(A_{\mathcal K})$, so that $|A_{\mathcal K}\cap U|=|\tilde A\cap\tilde U|$ and $|\tilde A|=|A_{\mathcal K}|$ is even by Step 1.
Since $|\tilde A|$ is even, summing Lemma~\ref{lem:lex}(a) over $z\in\tilde A$ gives
\begin{equation}\label{eq:parity}
|A_{\mathcal K}\cap U|\ \equiv\ \sum_{t=1}^m\ \sum_{f\in E(\Omega):\ \pi(f)\in S_t}|\tilde A\cap Z_f|\pmod2 .
\end{equation}

\emph{Step 4: separation.}
Fix $t$, an edge $e\in G_t$ of $\mathcal K$ with $\kappa(e)=\{y,y+e_a\}$, and $f\in E(\Omega)$ with $\pi(f)\in S_t$. We claim $\1_{Z_f}(y)=\1_{Z_f}(y+e_a)$.
Write $g_{t,e}=\pi\circ\tilde g$. Then $\pi(\tilde g(\{i,j\}))=e=\pi(\kappa(e))$, and two lattice edges with the same image under $\pi$ differ by a translation in $n\Z^d$, since $n\ge3$ (they coincide if $\Gamma=Q$); composing $\tilde g$ with that translation, which does not change $g_{t,e}$, we may assume $\tilde g(\{i,j\})=\{y,y+e_a\}$.
Suppose $\1_{Z_f}(y)\ne\1_{Z_f}(y+e_a)$.
By Lemma~\ref{lem:lex}(b), $f^-_a\in\{y_a,y_a+1\}$, and $|f^-_c-y_c|\le n_c\le\rp-1$ for all $c$ since both points lie in $\Omega$.
So $f^-\in T(y,a)\subseteq\tilde g(\Vo)$ by Lemma~\ref{lem:slab}, and $\pi(f^-)\in g_{t,e}(\Vo)$ is an endpoint of the edge $\pi(f)\in S_t$. This contradicts (S5).

\emph{Step 5: conclusion.}
Fix $t$ and $f\in E(\Omega)$ with $\pi(f)\in S_t$.
By Step 4, $\1_{Z_f}\circ\kappa$ is constant across every edge of $G_t$ in $\mathcal K$, hence constant on every component $C$ of $(\Gamma,G_t)$ contained in $\mathcal K$; as $|A\cap C|$ is even, $|\kappa(A\cap C)\cap Z_f|$ is even.
These components partition $\mathcal K$ (Step 1), so $|\tilde A\cap Z_f|$ is even.
By \eqref{eq:parity}, $|A_{\mathcal K}\cap U|$ is even, contradicting Step 1.
Hence $N\ge\rp$.
\end{proof}

\section{Strips: proof of Theorem~\ref*{thm:C}}\label{sec:strips}

We use the effective chain of \cite[\S\S2--4]{P2}; we recall what we need, with the notation of that paper.
Under \hG\ fix the zone-forcing pattern of \cite[Lemma~2.4, p.~9]{P2}, in which all couplings of a block of $b$ columns lie in a short window around $a$, with $a\le\delta_0$, $\ell=2|\Lambda|+1$, $b=2\ell+1=4|\Lambda|+3$ and $\tau=+$ (the all-plus column), as in \cite[\S4, p.~15]{P2}.
The forcing blocks of this pattern are of the type used by Arguin and Hanson \cite[\S2.2, Prop.~2.1]{AH}.
The grid blocks $\mathcal B_m=\{mb,\dots,mb+b-1\}\times\Lambda$ on which all couplings lie in the window of the pattern are the $F$-blocks; they occur independently with probability $p_F\in(0,1)$, and their middle columns form the set $\Phi=\{c_i:\ i\in\Z\}$ of forced columns, enumerated increasingly \cite[\S2.3, p.~10]{P2}.
Between consecutive forced columns lies the segment $i$, with sites $S_i=\{c_i+1,\dots,c_{i+1}-1\}\times\Lambda$, edge set $E_i$ (the edges with an endpoint in $S_i$), length $d_i=c_{i+1}-c_i$ and effective coupling $K_i\ne0$ \cite[\S2.3, p.~10, and \S3.1, p.~11]{P2}.
For $x\in\Z$, $\iota(x)$ is the index with $c_{\iota(x)}\le x<c_{\iota(x)+1}$.
For a box $V$, $I(V)$ is the set of indices $i$ such that the blocks of $c_i$ and $c_{i+1}$ lie in the columns of $V$ (the complete segments).
We use:
\begin{enumerate}
\item[(I1)] \cite[Def.~2.3 and Lemma~2.4, pp.~8--9]{P2}: if the block of a forced column $c$ lies in the columns $[x_1,x_2]$ of $V$, then every ground state on $V$ with an end condition equals $\tau$ or $-\tau$ on $C_c$ (the open interior of the block avoids $B$).
\item[(I2)] \cite[Lemma~3.3, p.~13]{P2}: if $e\in E_\iota$ with $\iota\in I(V)$, then $\Ev_V(e)\subseteq\{|K_\iota|<|K_i|\ \text{for all}\ i\in I(V)\setminus\{\iota\}\}$. The lemma states this for the boxes $V_L=\{-L,\dots,L\}\times\Lambda$, but its proof uses only parts (b) and (e) of the lemma with the forced columns of $V$ whose blocks lie in $V$, which hold for every box with an end condition.
\item[(I3)] \cite[Prop.~3.4(a), p.~14]{P2} (for $e$ not a column edge of a forced column): if $x_e-x_1\ge L$ and $x_2-x_e\ge L$, then $\Pp(\iota(x_e)\notin I(V))\le2(1-p_F)^{\lfloor L/b\rfloor-1}$.
\item[(I4)] \cite[Lemma~2.6(b),(c), p.~10]{P2}: the segment data $\Xi_i$ (the number $G_i$ of non-$F$-blocks between the blocks of $c_i$ and $c_{i+1}$, and the couplings of segment $i$, on $E_i$ and the column edges of $C_{c_{i+1}}$, translated by $-c_i$ columns) satisfy: $(\Xi_{\iota(x)+j})_{j\ne0}$ are i.i.d.\ with a law $\nu$, independent of $\Xi_{\iota(x)}$, under which $G:=d/b-1$ is geometric; and $\Xi_{\iota(x)}$ has density $p_F(G+1)$ with respect to $\nu$. In particular these laws do not depend on $x$.
\item[(I5)] \cite[\S4.2, p.~16]{P2}, from \cite[Lemmas~4.1 and~4.2, pp.~15--16]{P2}: with $\Fs(t):=\nu(|K|\le t)$, there is $C$ with $\E\big[(1-\Fs(|K_{\iota(x)}|))^n\big]\le C/n$ for all $n\ge1$. (There it is shown for $x=0$, with $K_0:=K_{\iota(0)}$, $G_0:=G_{\iota(0)}$ and the constants $c_\star,s_\star>0$ of \cite[Lemma~4.2]{P2}: $(1-\Fs(t))^n\le(1-p_Fc_\star s_\star)^n+e^{-p_Fc_\star nt}$ by Lemma~4.2, and $\E[e^{-\lambda|K_0|}\mid G_0]\le C(G_0+1)/\lambda$ by Lemma~4.1; by (I4) the same holds for every $x$.)
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Constants $c,C>0$ depend only on $\mu$ and $\Lambda$ and may change from line to line.
Since probabilities are at most $1$, it suffices to prove the bound for $r\ge r_0$, for a constant $r_0\ge\ell$ chosen below, and then to enlarge $C$; note $R\ge r\ge r_0$.
Let $\iota:=\iota(x_e)$.

\emph{Case 1: $e$ is a column edge of $C_{x_e}$ and $x_e\in\Phi$.}
As $r\ge\ell$, the block of $x_e$, which consists of the columns $x_e-\ell,\dots,x_e+\ell$, lies in $[x_1,x_2]$.
By (I1), every $\sigma^\gamma$ equals $\pm\tau$ on $C_{x_e}$, so $\sigma^\gamma_e=\tau_e$ for all $\gamma$, and $\Ev_V(e)$ does not occur.

\emph{Case 2: otherwise.}
Then $e\in E_\iota$: a column edge of a column $x_e\notin\Phi$ has both endpoints in $S_\iota$; a horizontal edge has its right endpoint in $S_\iota$ unless $x_e+1=c_{\iota+1}$, in which case its left endpoint $x_e=c_{\iota+1}-1>c_\iota$ lies in $S_\iota$, since $d_\iota\ge b\ge3$.
By (I2),
\[
\Ev_V(e)\subseteq\{\iota\notin I(V)\}\cup\{\iota\in I(V),\ |K_\iota|<|K_i|\ \forall i\in I(V)\setminus\{\iota\}\}.
\]
By (I3) with $L=r$, the first event has probability at most $2(1-p_F)^{\lfloor r/b\rfloor-1}\le Ce^{-cr}$.

For the second event, suppose first that $R=x_2-x_e$.
Let $\bar c:=p_F/(8b)$ and $n:=\lceil\bar cR\rceil$.
On $\{\iota\in I(V)\}\cap\{c_{\iota+n+1}+\ell\le x_2\}$ the segments $\iota+1,\dots,\iota+n$ are complete, so the second event is contained in
\[
\{c_{\iota+n+1}+\ell>x_e+R\}\cup\{|K_\iota|<|K_{\iota+j}|\ \text{for}\ 1\le j\le n\}.
\]
Running the proof of \cite[Prop.~3.4(b), p.~14]{P2} with $L=R$ (it uses only $x_2-x_e\ge L$) gives, for $R$ larger than a constant (we take $r_0$ at least that constant),
\[
\Pp(c_{\iota+n+1}+\ell>x_e+R)\le\Pp(d_\iota>R/2)+\Pp\Big(\sum_{j=1}^nd_{\iota+j}>R/2-\ell\Big)\le e^{-cR}.
\]
This uses $c_{\iota+1}-x_e\le d_\iota$, the size-biased geometric tail of $d_\iota$, and a Chernoff bound for the i.i.d.\ geometric variables $d_{\iota+j}/b$ (I4).
By (I4), $(K_{\iota+j})_{j\ge1}$ are i.i.d.\ with $\Pp(|K_{\iota+j}|>t)=1-\Fs(t)$ and independent of $K_\iota$, so the second probability equals $\E[(1-\Fs(|K_\iota|))^n]\le C/n\le C/R$ by (I5).

If instead $R=x_e-x_1$, the same argument applies on the left.
On $\{\iota\in I(V)\}\cap\{c_{\iota-n}-\ell\ge x_1\}$ the segments $\iota-n,\dots,\iota-1$ are complete.
Since $x_e-c_\iota<d_\iota$ and $c_\iota-c_{\iota-n}=\sum_{j=1}^nd_{\iota-j}$,
\[
\{c_{\iota-n}-\ell<x_e-R\}\subseteq\{d_\iota>R/2\}\cup\Big\{\sum_{j=1}^nd_{\iota-j}>R/2-\ell\Big\},
\]
and (I4), (I5) give the same bounds for the segments $\iota-j$.

Adding the three contributions and using $e^{-cR}\le e^{-cr}$,
\[
\Pp(\Ev_V(e))\le Ce^{-cr}+e^{-cR}+\frac CR\le Ce^{-cr}+\frac CR .
\]
If $R=r^2$, then $r\,\Pp(\Ev_V(e))\le Cre^{-cr}+C/r\to0$.
\end{proof}

\begin{remark}
In the proof, the term $Ce^{-cr}$ bounds the probability that the near side of the edge contains no forced column whose block lies in $V$.
The term $C/R$ comes from the far side, where order $R$ complete segments compete to carry the single exception that a change of end condition can create \cite[Lemma~3.3(a),(b), p.~13]{P2}.
The density in \hG\ enters only through (I5).
\end{remark}

\pdfbookmark[1]{References}{references}
\raggedright

\end{document}